\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[margin=15mm]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Erdős Problem 250: A Short, Lean-Verified Proof by Partial Fractions},pdfauthor={C. M. Hong}}
\newtheorem*{mainthm}{Theorem}

\newcommand{\Z}{\mathbb Z}

\title[Erd\H{o}s Problem 250: Partial Fractions]{Erd\H{o}s Problem 250:\\ A Short, Lean-Verified Proof by Partial Fractions}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{26 December 2026}

\newcommand{\qb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{\!b}}

\makeatletter
\def\@settitle{\begin{center}\bfseries\MakeUppercase{\@title}\end{center}\vspace{-5pt}}
\makeatother
\newcommand{\mathlibversion}{\href{https://github.com/leanprover-community/mathlib4/tree/8a178386ffc0f5fef0b77738bb5449d50efeea95}{Mathlib v4.29.0}}
\IfFileExists{Erdos_250_Lean_Zenodo.zip}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{Erdos_250_Lean_Zenodo.zip} >>} file {Erdos_250_Lean_Zenodo.zip}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (Erdos_250_Lean_Zenodo.zip) /UF (Erdos_250_Lean_Zenodo.zip) /Desc (Lean sources, verification log and manuscript) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(Erdos_250_Lean_Zenodo.zip) \effile\space 0 R] >> }%
  \newcommand{\leanarchive}{\texttt{Erdos\_250\_Lean\_Zenodo.zip} (attached to this PDF)}%
}{\newcommand{\leanarchive}{\texttt{Erdos\_250\_Lean\_Zenodo.zip}}}
\newcommand{\paperdoi}{\href{https://doi.org/10.5281/zenodo.25645813}{doi:10.5281/zenodo.25645813}}
\begin{document}
\begin{abstract}
We give a complete, unconditional, Lean-verified proof of Erd\H{o}s Problem 250 that is significantly shorter than Zudilin's treatment and more elementary than Duverney's original proof. We prove that $\sum_{m\ge1}\sigma(m)b^{-m}$ is irrational for every integer $b\ge2$, where $\sigma(m)$ is the sum of the positive divisors of $m$. We multiply two partial-fraction expansions and clear the denominators with a single product. The cancellation $n^2-(n+1)^2=-2n-1$ gives $0<L_n<8b^{-2n-1}$ for the resulting linear form.
\end{abstract}
\maketitle\vspace{-14pt}
\raggedbottom
\setlength{\abovedisplayskip}{3pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{3pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{3pt}
\begin{mainthm}[Duverney \cite{D}]
Let $\sigma(m)=\sum_{r\mid m}r$. For every integer $b\ge2$, the number
\[
 Z_b=\sum_{m\ge1}\frac{\sigma(m)}{b^m}=\sum_{k\ge1}\frac{b^k}{(b^k-1)^2}
\]
is irrational.
\end{mainthm}
The case $b=2$ answers Erd\H{o}s Problem 250. For algebraic $q$ with $0<|q|<1$, Nesterenko's theorem \cite{N} implies that $P(q)=1-24\sum_{m\ge1}\sigma(m)q^m$ is transcendental. Zudilin \cite[\S7, (73)]{Z} uses this construction for the stronger goal of bounding the irrationality measure.

\begin{proof}
The equality follows by summing $\sum_{r\ge1}r b^{-kr}=b^k/(b^k-1)^2$ over $k$ and grouping by $m=kr$.
Fix $n\ge1$. Put $P_m=\prod_{j=1}^m(b^j-1)$, $P_0=1$, $Q(x)=\prod_{j=0}^n(b^jx-1)$ and
\[
 S=\sum_{k\ge1}\left.\frac{x\prod_{r=1}^n(x-b^r)}{Q(x)^2}\right|_{x=b^k}.
\]
The first $n$ terms vanish. For $x=b^k$ with $k>n$, we have $0<\prod_{r=1}^n(x-b^r)\le x^n$. Since $x-1\ge x/2$ and $b^jx-1\ge x(b^j-1)$, pairing the factors and then squaring gives
\[
 \frac{P_n}{Q(x)}=\frac1{x-1}\prod_{j=1}^n\frac{b^j-1}{b^jx-1}\le\frac2{x^{n+1}},
 \qquad 0<P_n^2 S\le4\sum_{k>n} b^{-k(n+1)}
 \le\frac{4b^{-(n+1)^2}}{1-b^{-1}}\le 8b^{-(n+1)^2}.
\]
\noindent
Expand $\prod_{r=1}^n(x-b^r)/Q(x)$ and $P_n/Q(x)$ in the basis $1/(b^ix-1)$, $0\le i\le n$. Multiplying by $b^ix-1$ and evaluating at $x=b^{-i}$ gives the respective coefficients
\[
 A_i=(-1)^{n-i}b^{i(i+1)/2-ni}\qb{n+i}{i}\qb{n}{i},
 \qquad B_i=(-1)^i b^{i(i+1)/2}\qb{n}{i}.
\]
Here $\qb{m}{i}=P_m/(P_iP_{m-i})$ is integral by $\qb{m}{i}=\qb{m-1}{i-1}+b^i\qb{m-1}{i}$ and the endpoint values $1$.

Multiplying the expansions gives $P_n S=\sum_{i,j=0}^n A_i B_j K_{ij}$, where for $i\le j$
\[
 K_{ij}=\sum_{k\ge1}\frac{b^k}{(b^{k+i}-1)(b^{k+j}-1)}
 =\begin{cases}
 b^{-i}\bigl(Z_b-\sum_{\ell=1}^i b^\ell/(b^\ell-1)^2\bigr),&i=j,\\[3pt]
 (b^j-b^i)^{-1}\sum_{\ell=i+1}^j(b^\ell-1)^{-1},&i<j.
 \end{cases}
\]
Indeed, for $i<j$ multiplication by $b^j-b^i$ gives the telescoping difference $(b^{k+i}-1)^{-1}-(b^{k+j}-1)^{-1}$.

In each ordered term, $B_j$ clears $b^{\min(i,j)}$ from the symmetric kernel since $j(j+1)/2\ge\min(i,j)$. The remaining kernel denominators divide $P_n^2$, being products of at most two factors $b^\ell-1$ with $1\le\ell\le n$. Also $ni-i(i+1)/2\le n(n-1)/2$. Thus $L_n=b^{n(n-1)/2}P_n^3 S\in\Z\,Z_b+\Z$. Since $P_n<b^{n(n+1)/2}$,
\[
 b^{n(n-1)/2}P_n<b^{n(n-1)/2+n(n+1)/2}=b^{n^2},\qquad
 0<L_n<8b^{n^2-(n+1)^2}=8b^{-2n-1}.
\]
If $Z_b$ had denominator $v$, then $vL_n$ would be a positive integer tending to zero.
\end{proof}
\noindent{\footnotesize\textbf{Formal verification.} \leanarchive{}, \paperdoi. In Lean~4.29.0 with \mathlibversion, \texttt{E250.paper\_theorem} proves both series converge to the same irrational number by pole evaluation and the bound above. The proof uses no \texttt{sorry} and only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Source ID \texttt{1e6f7690a598cb02}.\par}

\par\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} 
The author directed and reviewed the work and takes full responsibility for it. Tools from Orchestration AI, Anthropic, OpenAI and Orly AI assisted with proofs, literature searches, computation and drafting.\par}

\end{document}